\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=1in,right=1in,top=.88in,bottom=.89in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
  urlcolor=blue!40!black]{hyperref}
\hypersetup{pdftitle={Irrational values of Dirichlet series with periodic coefficients},
  pdfauthor={twinheterodox},pdfsubject={Uniform irrationality counts and special values of Dirichlet series},
  pdfkeywords={Dirichlet series, periodic coefficients, irrationality, Hankel determinants}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Lfun}{\mathcal L_n}
\newcommand{\grids}{\mathcal Q_B}
\newcommand{\denoms}{\mathcal B_B}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\lcm}{lcm}
\title{\fontsize{18}{22}\selectfont Irrational values of Dirichlet series with periodic coefficients}
\author{twinheterodox}
\date{18 November 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(f\) be a nonzero rational-valued function of period \(D\), and write
\(L_f(j)=\sum_{n\ge1} f(n)n^{-j}\). For either prescribed parity we give
an explicit lower bound of order \(\sqrt{s\log\log s/\log s}\) for the
number of exponents \(2\le j\le s\) of that parity for which \(L_f(j)\)
is irrational. The bound is uniform in \(f\) for fixed \(D\). It applies,
for example, to every nonzero rational projection of a quartic Dirichlet
character modulo five. If \(f\) is even or odd, at most \(D-1\) exponents
\(j\ge2\) of the matching parity give zero. The nonzero values at distinct
exponents of that parity are linearly independent over the algebraic numbers.
\end{abstract}

\section{A uniform count in each parity}

Fix a positive integer \(D\). Assign a rational weight to each residue
class modulo \(D\), with at least one weight nonzero, and let \(f(n)\)
be the weight of the class of \(n\). For real \(x>1\) define the Dirichlet
series \(L_f(x)=\sum_{n\ge1}f(n)n^{-x}\). The constant choice \(f\equiv1\)
gives the Riemann zeta function \(\zeta\). A rational-valued Dirichlet
character \(f=\chi\) gives its \(L\)-function \(L(x,\chi)\).

Weights of opposite signs allow cancellation between residue classes.
Given an integer cutoff \(s\), how many even exponents \(2\le j\le s\)
must give an irrational value \(L_f(j)\), and how many odd exponents must
do so? We give a lower bound for each count that tends to infinity with
\(s\), uniformly over the weights for fixed \(D\). For \(\delta=0\) (even)
or \(\delta=1\) (odd), write
\[
 N_{f,\delta}(s)=\#\{2\le j\le s:j\in\Z,\ j\equiv\delta\pmod2,\
                    L_f(j)\notin\Q\},\qquad
 Y(s)=\sqrt{\frac{s\log\log s}{\log s}} .
\]
The constants are defined by the exact prime powers \(p^a\parallel D\).
An empty product equals one.
\[
 \kappa=\frac{\zeta(2)\zeta(3)}{\zeta(6)},\qquad
 K_D=\kappa\prod_{p^a\parallel D}\frac{p^{2-a}}{p^2-p+1},\qquad
 R_D=\prod_{p\mid D}(1+p^{-1}).
\]

\begin{theorem}\label{thm:main}
For every \(\epsilon>0\) there is an \(s_0(D,\epsilon)\) such that all integers
\(s\ge s_0(D,\epsilon)\), both parities \(\delta\), and every such \(f\) satisfy
\[
 N_{f,\delta}(s)\ \ge\ \bigl(2\sqrt{K_D/R_D}-\epsilon\bigr)Y(s).
\]
If \(f\) vanishes on all residues not coprime to \(D\), the coefficient
\(2\sqrt{K_D/R_D}\) can be replaced by \(2\sqrt{K_D}\).
If \(f(-n)=(-1)^\delta f(n)\) for every \(n\), at most \(D-1\) integers
\(j\ge2\) of parity \(\delta\) have \(L_f(j)=0\). The nonzero values at
distinct such exponents are linearly independent over \(\Qb\).
\end{theorem}

One choice of weights applies throughout each count, though it may change
with \(s\). In the \emph{matching parity}, defined by
\(f(-n)=(-1)^\delta f(n)\) for all \(n\), a Fourier expansion gives
\(L_f(j)=\alpha_j\pi^j\) with \(\alpha_j\) algebraic. The nonzero values
are thus distinct and transcendental. When the reflection identity fails,
a discrepancy between reflected weights makes a determinant nonzero.

\newpage
\subsection*{Examples and earlier results}
Let \(\chi\) be the quartic character modulo five with \(\chi(2)=\sqrt{-1}\).
For any \((a,b)\in\Q^2\setminus\{(0,0)\}\), the coefficients of
\(a\Re L(j,\chi)+b\Im L(j,\chi)\) on residues \(1,2,3,4\) are
\(a,b,-b,-a\). Theorem~\ref{thm:main} gives the coefficient
\(2\sqrt{5\kappa/21}\) at even exponents, including the imaginary part
alone, whose first coefficient is zero. The two odd quadratic characters
\(\chi_4,\chi_{-8}\), viewed modulo eight, likewise give \(2\sqrt{\kappa/6}\)
for every nonzero rational combination of \(\beta(j)=L(j,\chi_4)\) and
\(L(j,\chi_{-8})\). Their values at \(1,3,5,7\) are respectively
\((1,-1,1,-1)\) and \((1,1,-1,-1)\).

Fischler proved a uniform result for complex periodic coefficients. His
Theorem~2 gives at least \(2^{(1-\epsilon)\log s/\log\log s}\) values in
each parity outside any prescribed finite-dimensional rational vector space
\cite{Fischler}. For real characters of conductor at least two, Kumar and
Tosi obtained an irrationality count of order \(\sqrt{s/\log s}\) in the
opposite parity \cite[Theorem~1]{KT}. For individual characters of modulus
\(D\ge3\) with \(4\nmid D\), Mistiaen obtained a dimension bound of that
order over the cyclotomic field \(\Q(e^{2\pi\sqrt{-1}/D})\)
\cite[Th\'eor\`eme~1.0.5]{Mistiaen}, again in the opposite parity. Our conclusion concerns a count
uniform in rational coefficients. It attains the scale \(Y(s)\) proved
for odd zeta values by Fischler, Lai, Sprang and Zudilin (FLSZ)
\cite[Theorem~1.1]{FLSZ}, and for even beta values in
\cite[Theorem~1.1]{Beta}. For \(D=1\) and for \(\chi_4\) with \(D=4\)
we recover their respective coefficients \(2\sqrt\kappa\) and
\(2\sqrt{\kappa/3}\).

\subsection*{The two counts behind the proof}
When \(f(n)=(-1)^\delta f(-n)\), a Fourier evaluation and a bound on real
zeros give the last assertion of Theorem~\ref{thm:main}
(Section~\ref{sec:matching}). For the other case, we use the elimination
on rational grids of Fischler, Sprang and Zudilin \cite[\S5]{FSZ} and the
totient selection of Lai and Yu \cite[\S2]{LY}. The Hankel determinant
estimate and the criterion for a nonzero determinant come from FLSZ
\cite[\S\S3--5]{FLSZ}, in the form developed for the character modulo four
in \cite[\S\S3--6]{Beta}. We determine the grid cost for general \(D\)
and show how a discrepancy between two reflected residue classes survives
every nontrivial elimination.

Each grid \(1/q,\ldots,q/q\) supplies one weight. If fewer exponents give
irrational values than there are grids, we can choose a nonzero vector
of weights that cancels every irrational term. After clearing denominators,
the resulting determinants would be integers of absolute value below one
throughout a range of sizes, yet at least one would be nonzero. Proving
this last assertion requires some care because the weights can have either sign.

Write \(\varphi\) for Euler's totient. For \(B>1\) take the grid
denominators \(\grids=\{q\ge1:D\mid q,\ \varphi(q)\le B\}\).
For general support the allowed reduced denominators are
\(\denoms=\{b\ge2:\varphi(\lcm(b,D))\le B\}\). For support on residues
coprime to \(D\) take \(\denoms=\{b\in\grids:b\ge2\}\). Put
\[
 \Theta=\{a/b:b\in\denoms,\ 1\le a<b,\ (a,b)=1\},\quad h=|\Theta|.
\]
Thus \(|\grids|\) counts adjustable weights and \(h\) counts fractions
at which denominators may need clearing. Every contributing \(j/q\)
strictly between 0 and 1 reduces to some \(a/b\in\Theta\)
because \(\lcm(b,D)\mid q\), and if \((j,D)=1\) then \(D\mid b\). The reflected
fraction \(1-a/b\) has the same denominator. For instance \(2/8=1/4\)
requires a denominator smaller than the period on a general period-eight
grid. Put
\begin{equation}\label{eq:Acost}
 A=\prod_{b\in\denoms} b^{\varphi(b)}
            \prod_{b\in\denoms}\prod_{p\mid b}p^{\varphi(b)/(p-1)} .
\end{equation}
The factor for numerator progressions of length \(n\) will be \(A^n\),
at a logarithmic cost of \(n\log A\). There are asymptotically \(K_D B\)
weights and \(G B^2/2\) fractions, where \(G=K_D R_D\) for general
support and \(G=K_D\) on units. Section~\ref{sec:cost} gives
\(\log A\sim (G/2)B^2\log B\). For \(B=\lambda Y(s)\) with
\(\lambda<2/\sqrt G\), the determinant estimate still forces absolute
value below one. Thus the count of irrational exponents must reach the
number of weights, giving the coefficient \(2K_D/\sqrt G\).

\newpage
\section{From exceptional values to an integer determinant}\label{sec:arithmetic}
Take the integer \(s\equiv\delta\pmod2\) and set \(e=(-1)^s\).
It suffices to use these cutoffs with an arbitrarily small error, since
\(Y(s-1)/Y(s)\to1\). Fix \(s,B\) sufficiently large with \(B^2<s/100\).
Replace \(f\) by an integral multiple so that all \(f(j)\) are integers.
If \(N_{f,\delta}(s)<|\grids|\), there are integers \(w_q\), not all zero,
such that
\begin{equation}\label{eq:elim}
 \sum_{q\in\grids}w_q q^i=0
 \quad(2\le i\le s,\ i\equiv\delta\!\!\pmod2,\ L_f(i)\notin\Q).
\end{equation}
There are fewer homogeneous rational equations than weights. Choose a
positive integer \(A_0\) clearing the rational \(L_f(i)\) on the same range
and parity. Both choices are fixed as the even integer \(n\) below grows.
For \(i>1\), grouping the series by the residues of \(qv+j\) gives
\begin{equation}\label{eq:hurwitz}
 \sum_{j=1}^q f(j)\zeta(i,j/q)=q^i L_f(i),\qquad
 \zeta(i,\theta)=\sum_{v\ge0}(v+\theta)^{-i}.
\end{equation}
This is where the restriction \(D\mid q\) is used.

Write \((t)_r=t(t+1)\cdots(t+r-1)\) and \((t)_0=1\). For even \(n\ge2\)
use the rational function
\[
 R_n(t)=A^n(n!)^{s-h}
       \frac{\prod_{\theta\in\Theta}(t+\theta)_n}{(t)_{n+1}^{\,s}} .
\]
The numerator vanishes at the reflected shifts needed in the finite
Hurwitz tails. Since \(n\) is even, reflection gives \(R_n(-n-t)=eR_n(t)\).
For a polynomial \(U\) of degree at most \((n+1)s-nh-2\), put
\begin{equation}\label{eq:functional}
 \Lfun(U)=A_0\sum_{q\in\grids}w_q\sum_{j=1}^q f(j)\sum_{v\ge0}
 R_n(t)\,[U(t+n/2)+U(-t-n/2)]\big|_{t=v+j/q}.
\end{equation}
The degree condition makes the series absolutely convergent. The two
polynomial evaluations cancel for every odd test monomial, whatever
\(\delta\) is. For the Dirichlet exponent the reflection
\(R_n(-n-t)=(-1)^s R_n(t)\) forces the sum of the coefficients at
each pole order of parity opposite to \(s\) to vanish. Equation~\eqref{eq:hurwitz} turns the surviving
Hurwitz terms into \(L_f\)-values.

For \(2m\le(n+1)s-nh\) define the determinant in the monomial basis and the
factors for a second basis by
\[
 \Delta_{n,m}=\det_{0\le i,j<m}\Lfun(t^{i+j}),\qquad
 d_n=\lcm(1,\ldots,n),\quad
 E_{n,i}=(n!)^{\lfloor i/n\rfloor}(i\bmod n)!,\quad U_i(t)=(t)_i/E_{n,i}.
\]
Dividing \(U_i\) into blocks of length at most \(n\) ensures that
\(d_n^u\) clears its Taylor coefficient of order \(u\) at every integer.
The integer matrix we shall use is
\begin{equation}\label{eq:actual-integers}
 \boxed{d_n^{\,s}\Lfun(U_iU_j)\in\Z\quad(0\le i,j<m).}
\end{equation}
Consequently its determinant is the integer
\begin{equation}\label{eq:integer-det}
 J_{n,m}=\det_{0\le i,j<m}\!\bigl(d_n^{\,s}\Lfun(U_iU_j)\bigr)
       =H_{n,m}\Delta_{n,m},\qquad
 H_{n,m}=d_n^{sm}\prod_{i=0}^{m-1} E_{n,i}^{-2}.
\end{equation}
Each \(U_i\) has leading coefficient \(1/E_{n,i}\). Applying the triangular
change of basis on both sides gives exactly the last factor in
\eqref{eq:integer-det}.

\subsection*{Proof of the entrywise assertion}
We give the arithmetic argument since a weight on a nonunit residue can
require a shift with a smaller denominator. It uses the partial-fraction
divisibility argument of Sprang \cite[Lemma~1.4]{Sprang} and Fischler,
Sprang and Zudilin \cite[Lemma~2]{FSZ}, as applied in
\cite[Lemma~3.1]{FLSZ} and \cite[Lemmas~4.1--4.2]{Beta}.

For \(U=U_iU_j\) the degree bound gives a proper partial fraction expansion
\[
 \widetilde R(t)=R_n(t)[U(t+n/2)+U(-t-n/2)]
     =\sum_{k=0}^n\sum_{\ell=1}^s\frac{a_{\ell,k}}{(t+k)^\ell},
 \qquad d_n^{\,s-\ell}a_{\ell,k}\in\Z .
\]
For the divisibility, take the coefficient of order \(s-\ell\) at \(t=-k\)
after multiplication by \((t+k)^s\). Each of the \(s\) pole factors
\(n!(t+k)/(t)_{n+1}\) has constant term \((-1)^k\binom nk\), and its
other Taylor factors are geometric series with denominators powers of
\(k'-k\), \(0\le k'\le n\), \(k'\ne k\). Hence \(d_n^u\) clears
order \(u\). For each \(a/b\in\Theta\) use the numerator block
\[
 b^n\prod_{p\mid b}p^{\lfloor n/(p-1)\rfloor}\frac{(t+a/b)_n}{n!}.
\]
When \(p\mid b\) its prime factor clears \(v_p(n!)\). When \(p\nmid b\),
at an integer center the \(n\) factors of \(b^n(t+a/b)_n\) form an
arithmetic progression with step prime to \(p\). At least
\(\lfloor n/p^v\rfloor\) are multiples of \(p^v\). Taking a coefficient
of order \(u\) deletes \(u\) factors, losing at most \(u\) at each level
\(1\le v\le v_p(d_n)\). Thus \(d_n^u\) again clears the coefficient.
The product of the chosen numerator multipliers divides \(A^n\), by
grouping the \(\varphi(b)\) fractions with denominator \(b\).
Each \(U_i\) is a product of shifted blocks \((t+c)_r/r!\) with
\(c\in\Z\), \(r\le n\). The same deletion count applies to them, also
after the integer shifts by \(n/2\). Multiplication preserves this
Taylor-coefficient divisibility.

Put \(\rho_\ell=\sum_k a_{\ell,k}\). The decay \(\widetilde R(t)=O(t^{-2})\)
gives \(\rho_1=0\), including when \(s\) is odd. Reflection gives
\(a_{\ell,n-k}=(-1)^{s+\ell}a_{\ell,k}\), so \(\rho_\ell=0\) on the
other parity. For an active grid fraction \(0<\theta\le1\) this yields
\begin{align}
 \sum_{v\ge0}\widetilde R(v+\theta)
   &=\rho_{0,\theta}+
       \sum_{\substack{2\le\ell\le s\\\ell\equiv s\ (2)}}
                         \rho_\ell\zeta(\ell,\theta),\nonumber\\
 \rho_{0,\theta}&=-\sum_{k=1}^n\sum_{v=0}^{k-1}
                    \sum_{\ell=1}^s\frac{a_{\ell,k}}{(v+\theta)^\ell}.
                    \label{eq:finite-tail}
\end{align}
One may first truncate at a common upper limit. The harmonic terms cancel
there, and the upper boundary terms tend to zero.

We claim \(d_n^s\rho_{0,\theta}\in\Z\). For \(\theta=1\) this follows
from \(1\le v+1\le n\). For a fractional shift, consider \(n=k=2\),
\(v=1\), \(\theta=2/5\). Here \(v+\theta=7/5\), so its reciprocal has a
factor of 7 in the denominator, although \(d_2=2\). At \(t_0=-3/5\) the
reflected block \((t+3/5)_2\) vanishes. The sum at pole \(k=2\) can
therefore be recovered from the two other poles, whose offsets
\(-3/5\) and \(2/5\) are both units at 7.

In general, for \(\theta<1\) fix \(k,v\) in
\eqref{eq:finite-tail} and a prime \(p\). If \(v_p(v+\theta)\le v_p(d_n)\),
the scaled terms are individually \(p\)-integral. Otherwise evaluate
\(\widetilde R\) at \(t_0=-k+v+\theta\). This is a regular point and the
factor at index \(k-v-1\) in \((t+1-\theta)_n\) vanishes. Thus the
sum over \(\ell\) at pole \(k\) equals the negative of the sum over all
other poles. For \(k'\ne k\),
\[
 v_p(t_0+k')=v_p(k'-k)\le v_p(d_n).
\]
Every term in the replacement is \(p\)-integral after scaling. This proves
the claim at every prime. Finally \eqref{eq:hurwitz} gives the coefficient
\(A_0\rho_\ell\sum_q w_q q^\ell\) of \(L_f(\ell)\).
Equation~\eqref{eq:elim} eliminates the irrational terms, and \(A_0\)
clears the rational values. This proves \eqref{eq:actual-integers}.%
\footnote{Of 960 finite-tail sums checked, 462 had at least one
nonintegral scaled summand. In \texttt{checks/} (GitHub) or
\texttt{anc/checks/} (Hexagon), run \texttt{python3 kernel\_checks.py}.}

\section{How the largest grid gives a nonzero determinant}\label{sec:signed}

Zudilin used positive moment determinants in an irrationality criterion
\cite[Proposition~2]{Zdet}. FLSZ \cite[\S1]{FLSZ} credit the construction
of Fauzan \cite[\S2.4]{Fauzan} as a precursor of their Hankel determinant.
Here the weights can have both signs. To prove nonvanishing we will follow
one residue class through the two tails of the moment functional. Define
\[
 X=\Z+(\Theta\cup\{1\}),\qquad
 W(x)=\sum_{\substack{q\in\grids\\ qx\in\Z}}w_q f(qx),\qquad
 \widehat R(z)=R_n(z-n/2).
\]
We have \(W(x+1)=W(x)\) since \(D\mid q\).
The signed measure representing \(\Lfun\) has masses on \(X\) given by
\begin{equation}\label{eq:mass}
 a_x=\begin{cases}
 A_0W(x)\widehat R(x), &x>n/2,\\
 eA_0W(-x)\widehat R(x), &x<-n/2,\\
 0,&|x|\le n/2 .
 \end{cases}
\end{equation}
Extend the masses by zero off \(X\). The first line follows by collecting
equal positive evaluation points in \eqref{eq:functional}, and the second
from \(\widehat R(-x)=e\widehat R(x)\). In particular the mirror points
\(x\) and \(-x\) have equal masses.

For \(\theta\in\Theta\cup\{1\}\), periodicity compares \(k+\theta\) with
\(-k+\theta\). These points are
on opposite tails in the \emph{same} class modulo one, at distance \(2k\).
For sufficiently large positive integers \(k\), the kernel is regular
and nonzero there. Dividing the masses in \eqref{eq:mass} by its value
at each point gives \(A_0W(\theta)\) and \(eA_0W(-\theta)\).
The determinant criterion below asks whether a difference equation has
a rational solution. Such a solution would make these two numbers residues
of a one-periodic meromorphic function, forcing them to agree.

Return to \(f=\Im\chi\) modulo five, whose values at \(1,2,3,4\) are
\(0,1,-1,0\). Take even exponents, so \(e=1\), and give the 5- and
10-grids weights \(4\) and \(-1\), with all other weights zero.
Since \(4\cdot5^2-10^2=0\), the coefficient of \(L_f(2)\) cancels.
Both grids hit \(1/5=2/10\). The 5-grid samples the zero at \(1\),
whereas the 10-grid samples the first discrepancy between \(f(j)\)
and \(f(-j)\), at \(j=2\). Thus
\[
 W(1/5)=4f(1)-f(2)=-1,\qquad W(-1/5)=4f(-1)-f(-2)=1 .
\]
A one-periodic function cannot have residues \(-A_0\) and \(A_0\)
at \(k+1/5\) and \(-k+1/5\), respectively.

In general put \(g(j)=f(j)-ef(-j)\). When \(g\) is nonzero, let \(j_0\)
be the first positive index with \(g(j_0)\ne0\), and let \(q_*\) be the
largest grid denominator with \(w_{q_*}\ne0\). Set \(\theta_*=j_0/q_*\),
so \(0<\theta_*\le1\) since \(j_0\le D\le q_*\). A smaller grid hits
\(\theta_*\) only if \(q\theta_*\) is a positive integer below \(j_0\),
where the discrepancy is zero. Consequently
\begin{equation}\label{eq:witness}
 W(\theta_*)-eW(-\theta_*)=w_{q_*}g(j_0)\ne0 .
\end{equation}
At least one of \(f(j_0)\) and \(f(-j_0)\) is nonzero, and the set of
fractions is closed under reflection. Thus \(X\) contains this class
even if only one tail carries mass there. The endpoint \(\theta_*=1\)
is included in \(X\).

\begin{proposition}\label{prop:nonzero}
Suppose \(g\) is not identically zero.
Put \(d=s+h+2\) and \(T=(n+1)s-nh-1\). If \(d\le T\) and
\(M\ge1\) is an integer with \(2(M+d-1)-2<T\), then
\(\Delta_{n,m}\ne0\) for some \(M\le m\le M+d-1\).
\end{proposition}
\begin{proof}
The absolute moment of order \(T-1\) exists, since its summands are
\(O(|x|^{-2})\) on finitely many translates of \(\Z\).
The successive ratio of \(\widehat R\) is \(Q(z)/P(z)\), where
\begin{align*}
 P(z)&=(z+1+n/2)^{s+1}(z-n/2)\prod_{\theta\in\Theta}(z+\theta-n/2),\\
 Q(z)&=(z-n/2)^{s+1}(z+1+n/2)\prod_{\theta\in\Theta}(z+\theta+n/2).
\end{align*}
These polynomials have degree \(d\). Periodicity gives
\(P(x)a_{x+1}=Q(x)a_x\) along either tail. At a noninteger transition
\(x=n/2-1+\theta\) or \(x=-n/2-\theta\), use the factor indexed by
\(1-\theta\) in \(P\) or by \(\theta\) in \(Q\), respectively. At the
integer transitions \(x=n/2\) and \(x=-n/2-1\), use \(z-n/2\) in \(P\)
and \(z+1+n/2\) in \(Q\). This proves the recurrence for every real \(x\).

The Cauchy transform \(F(z)=\sum_{x\in X} a_x/(z-x)\) consequently solves
\[
 P(z)F(z+1)-Q(z)F(z)=C(z),\quad
 C(z)=\sum_{x\in X}a_x
 \left(\frac{P(z)-P(x-1)}{z-(x-1)}-\frac{Q(z)-Q(x)}{z-x}\right).
\]
The moment bound makes \(C\) a polynomial, and the simple fractions cancel
by the recurrence. The signed-measure criterion of FLSZ
\cite[Lemma~5.1 and Proposition~5.4]{FLSZ} gives the stated nonzero
principal determinant if this difference equation has no rational solution.

Suppose \(r\in\C(z)\) solved the equation. Then \(F-r\) solves its
homogeneous part, and the successive-ratio identity makes
\((F-r)/\widehat R\) one-periodic. For all sufficiently large \(k\),
\(r\) is regular at both \(k+\theta_*\) and \(-k+\theta_*\). The
residue of \(F\) is the mass at each point, with residue zero when
that mass vanishes. By \eqref{eq:mass} the residues of the periodic
function there would therefore be \(A_0W(\theta_*)\) and
\(eA_0W(-\theta_*)\). Their difference is nonzero by \eqref{eq:witness},
which rules out the rational solution.
\end{proof}

A zero residue on one tail occurs already for the indicator of the class
\(2\bmod3\) with \(e=1,\ w_3=1,\ w_6=-1\) and all other weights zero.
Here \(j_0=1\), and only the 6-grid hits \(\theta_*=1/6\), giving
\(W(1/6)=0\) and \(W(-1/6)=-1\).%
\footnote{In \texttt{checks/} (GitHub) or \texttt{anc/checks/} (Hexagon),
run \texttt{python3 profile\_checks.py}. It checks the two-tail
identity on 31,340 choices of profile, parity and weights, including
20,204 with exactly one zero tail residue.}

\section{The cost of the fractions}\label{sec:cost}

\begin{lemma}\label{lem:density}
For fixed \(D\) and the two denominator choices on page~\pageref{eq:Acost},
as \(B\to\infty\),
\[
 |\grids|\sim K_D B,\qquad h\sim \tfrac12 G B^2,\qquad
 \log A\sim \tfrac12 G B^2\log B,\qquad
 G=\begin{cases}K_D R_D&\text{for general support},\\
 K_D&\text{for support on units}.\end{cases}
\]
\end{lemma}
\begin{proof}
Let \(T_M(x)\) count positive multiples \(q\) of \(M\) with
\(\varphi(q)\le x\). Dressler's inverse-totient theorem gives
\(T_1(x)\sim\kappa x\) \cite[Theorem~1.1]{Dressler}.
To impose \(p^a\mid q\) for a prime \(p\nmid M\), suppose
\(T_M(x)\sim K_Mx\), and let \(g(x)\) count the same multiples with
\(p\nmid q\). Sorting by the valuation of \(q\) gives
\[
 T_M(x)=g(x)+\sum_{k\ge1}g(x/t_k),\quad
 t_k=(p-1)p^{k-1},\quad \sigma=\sum_{k\ge1}t_k^{-1}=\frac{p}{(p-1)^2}.
\]
Then \(g(x)/x\to c=K_M/(1+\sigma)\). Indeed \(g(x)/x\) is bounded
for \(x>0\) (and is zero for \(x<1\)). Subtract the proposed constant
after dividing by \(x\). For \(p\ge3\), the limsup of the absolute error is
at most \(\sigma\) times itself, with \(\sigma<1\); the summable weights
bound the tail uniformly. For \(p=2\), \(t_1=1\) gives \(2g(x)\) on the
right, and the remaining weights sum to one, giving a factor \(1/2\).
Restoring the terms \(k\ge a\) multiplies \(K_M\) by
\(\sum_{k\ge a}t_k^{-1}/(1+\sigma)=p^{2-a}/(p^2-p+1)\).
Induction gives \(|\grids|\sim K_D B\).

For support on units, \(h=\sum_{q\in\grids,\,q\ge2}\varphi(q)\);
partial summation gives \(h\sim K_DB^2/2\). For general support, include
temporarily \(b=1\) and group by \(q=\lcm(b,D)\). One has
\[
 \sum_{\lcm(b,D)=q}\varphi(b)=
 \varphi(q)\prod_{\substack{p^a\parallel D\\v_p(q)=a}}\frac{p}{p-1}.
\]
At a prime with \(v_p(q)=a=v_p(D)\), the local sum is
\(\sum_{j=0}^a\varphi(p^j)=p^a\). At the other primes the exponent of
\(b\) is fixed. For any subset of the primes dividing \(D\), requiring
\(v_p(q)=v_p(D)\) at each selected prime has relative density
\(\prod_p(1-1/p)\) among \(\grids\), by inclusion--exclusion and
\(K_{Dp}=K_D/p\) for \(p\mid D\). Partial summation gives the same
proportion with weight \(\varphi(q)\). Expanding the displayed product as
factors \(1+\mathbf1_{v_p(q)=a}/(p-1)\) therefore multiplies the leading
coefficient by \(\prod_{p\mid D}(1+1/p)=R_D\).

Finally every \(b\in\denoms\) has \(\varphi(b)\le B\). The full-grid
estimates \cite[(2.2) and Lemma~2.4]{LY}, \cite[Lemmas~2.1--2.2]{FLSZ}
give \(b\ll B\log\log B\), \(h+1\le B^2\) eventually, and a contribution
\(O(B^2(\log\log B)^2)\) to \(\log A\) from the second product of
\eqref{eq:Acost}. In the first product the terms with
\(\varphi(b)\le B/\log B\) have total \(\varphi\)-weight
\(O((B/\log B)^2)\) by the unrestricted count. On the remainder,
\(\log B-\log\log B\le\log b\le\log B+O(\log\log B)\).
These bounds give the stated asymptotic.
\end{proof}

\section{The size of the same integer}\label{sec:size}

The analytic basis puts zeros at the earliest grid points, where
\(R_n(t)\) is largest. Since this basis is monic, changing to it preserves
the unscaled determinant. This is the estimate of FLSZ
\cite[Proposition~4.1]{FLSZ} and of the even-beta paper
\cite[Proposition~5.1]{Beta}. We give the bounds here to keep track of
the dependence on the elimination weights and on \(f\).

Let \(B_0=1+\max\grids\) and
\(C_0=4A_0 B_0^s\max_{1\le j\le D}|f(j)|\sum_{q\in\grids}q|w_q|\).
If \(2m\le(s-B^2-10)n\), then
\begin{equation}\label{eq:size}
 |J_{n,m}|\le(C_0m)^m A^{mn}\exp\{m^2+(2s+10B^2)mn\}
          \left(\frac{10B^2n}{m}\right)^{(s-B^2)mn-2m^2}.
\end{equation}
To see which matrix sizes are useful, take \(B=\lambda Y(s)\) for fixed
\(\lambda>0\) and consider \(m/n\to C_s\) at each cutoff \(s\).
After taking logarithms in \eqref{eq:size} and dividing by \(mn\), the
two terms that govern the leading rate are the arithmetic cost
\(\log A\) and \((s-B^2-2C_s)\log(10B^2/C_s)\).
As \(s\) grows we want \(C_s/B^2\) large so that the logarithm is negative,
and \(C_s=o(s)\) so that its multiplier stays asymptotic to \(s\). Taking
\[
 C_s=\frac{s}{\log\log s}\qquad\text{gives}\qquad
 \frac{C_s}{B^2}=\frac{\log s}{\lambda^2(\log\log s)^2}.
\]
The logarithm of this ratio is asymptotic to \(\log\log s\), giving
decay on the \(s\log\log s\) scale of the arithmetic cost.

To prove \eqref{eq:size}, observe that for each \(v\), imposing zeros at both signs of all \(h+1\)
candidate shifts costs \(2(h+1)\) degrees. A polynomial of degree \(i\)
can therefore remove the first \(\nu_i=\lfloor i/(2h+2)\rfloor\)
levels. Use the monic polynomial
\[
 V_i(z)=z^{\,i-(2h+2)\nu_i}
      \prod_{\theta\in\Theta\cup\{1\}}\prod_{v=0}^{\nu_i-1}
                  (z^2-(v+\theta+n/2)^2).
\]
It vanishes at both signs of
\(t+n/2\) for every active \(t=v+j/q\) with \(v<\nu_i\), including
\(j/q=1\). For \(v\ge\nu_i\) each root has absolute value at most
\(t+n/2\), giving \(|V_i(\pm(t+n/2))|\le(t+n)^i\). Let \(S_i\)
be the sum for \(\Lfun(V_i^2)\) with absolute weights. Positivity of
\(R_n(t)\) for \(t>0\), Cauchy--Schwarz and the determinant expansion give
\[
 |\Delta_{n,m}|\le m!\prod_{i<m}S_i .
\]
For \(t\ge1/(B_0-1)\) one has
\((t)_{n+1}\ge(n!/B_0)(1+t/n)^{n+1}\). Combine this with
\((t+\theta)_n\le(t+n)^n\) and \(n!\ge(n/\mathrm e)^n\) to get
\[
 R_n(t)\le B_0^s A^n\exp(hn)
                  \left(\frac{n}{t+n}\right)^{(n+1)s-nh}.
\]
Put \(e_i=(n+1)s-nh-2i\) and \(E=(s-B^2)n-2m\). The range of \(m\)
gives \(e_i-1>10n\) and \(e_i-1\ge E>0\).
Integral comparison of the tail \(\sum_{v\ge\nu_i}(1+(v+j/q)/n)^{-e_i}\)
gives at most \(2(1+\nu_i/n)^{-(e_i-1)}\). Since \(h+1\le B^2\),
\(1+\nu_i/n>(i+1)/(2B^2n)\). Consequently
\[
 S_i\le C_0 A^n \exp(B^2n)n^{2i}
                \left(\frac{2B^2n}{i+1}\right)^E .
\]
When the last base exceeds one we have simply bounded the preceding tail
factor \((1+\nu_i/n)^{-(e_i-1)}\) by one. In the product of these estimates,
\[
 \prod_{i=0}^{m-1} n^{2i}\left(\frac{2B^2n}{i+1}\right)^E
  =n^{m(m-1)}\left(\frac{(2B^2n)^m}{m!}\right)^E .
\]
Use \(m!\ge(m/\mathrm e)^m\) in this denominator.
The factor \(H_{n,m}\) supplies the reciprocal power of \(n\).
Indeed the bounds \(d_n\le\exp(2n)\) and
\(\log E_{n,i}\ge i\log n-i-n\) give
\(H_{n,m}\le n^{-m(m-1)}\exp(m^2+2(s+1)mn)\). Using \(m!\le m^m\) in
the determinant expansion now yields \eqref{eq:size}.

\subsection*{Completing the count when the reflected profiles differ}
Now fix \(0<\lambda<2/\sqrt G\). With \(B=\lambda Y(s)\) and
\(C_s=s/\log\log s\) as above, for all sufficiently large \(s\),
\[
 B^2<s/100,\qquad 2C_s<s-B^2-10 .
\]
Fix such an \(s\) and a profile with \(g\ne0\), and assume as before that
\(N_{f,\delta}(s)<|\grids|\). For every sufficiently large even \(n\),
take \(M=\lceil C_s n\rceil\). Since \(h+1\le B^2\) and \(d\) is fixed,
Proposition~\ref{prop:nonzero} gives a nonzero determinant of order
\(m\in[M,M+d-1]\) in the range of \eqref{eq:size}. Thus \(m/n\to C_s\).
The integer \(J_{n,m}\) has absolute value at least one, so
\begin{align*}
 0&\le\limsup_{\substack{n\to\infty\\2\mid n}}
                    \frac{\log |J_{n,m}|}{mn}\\
  &\le\log A+C_s+2s+10B^2+
                 (s-B^2-2C_s)\log(10B^2/C_s).
\end{align*}
In this first limit \(\log(C_0m)/n\to0\), however large the rational
denominators or the coefficients at this particular \(s\) were. The right
side therefore depends only on \(s\) and the chosen denominator set.
By Lemma~\ref{lem:density},
\[
 \log A=(G\lambda^2/4+o(1))s\log\log s,\qquad
 \log(10B^2/C_s)=-\log\log s+2\log\log\log s+O(1).
\]
The upper bound is \((G\lambda^2/4-1+o(1))s\log\log s\), strictly
negative for every sufficiently large \(s\). This contradiction yields
\(N_{f,\delta}(s)\ge|\grids|\). Taking \(\lambda\) arbitrarily close to
\(2/\sqrt G\) from below gives the coefficient \(2K_D/\sqrt G\), uniformly
in \(f\). The two values of \(G\) in Lemma~\ref{lem:density} give the
first two constants of Theorem~\ref{thm:main}.

\newpage
\section{Matching parity and the number of distinct values}\label{sec:matching}

Suppose \(f(-n)=(-1)^\delta f(n)\). Here the two reflected coefficients
agree with the prescribed sign and finite Fourier analysis gives more
information. Put \(\omega=\exp(2\pi\sqrt{-1}/D)\) and write
\(f(n)=\sum_{\ell=0}^{D-1}c_\ell\omega^{\ell n}\), with
\(c_\ell=D^{-1}\sum_{r=1}^D f(r)\omega^{-\ell r}\) algebraic. For
\(j\ge2\) of parity \(\delta\), the contributions of \(n\) and \(-n\)
to the bilateral Dirichlet sum coincide. The absolutely convergent
Fourier series of the Bernoulli polynomial \(B_j\)
\cite[\S24.8(i)]{DLMF} gives, also at \(\ell=0\),
\begin{equation}\label{eq:bernoulli}
 2L_f(j)=-\frac{(2\pi\sqrt{-1})^j}{j!}
                    \sum_{\ell=0}^{D-1}c_\ell B_j(\ell/D).
\end{equation}
Thus \(L_f(j)=\alpha_j\pi^j\) with \(\alpha_j\in\Qb\).
Related matching-parity independence for individual characters is noted
in \cite[Remarque~2]{Mistiaen}. For the present profiles, a finite
relation among the nonzero values at distinct exponents with coefficients
\(\gamma_j\in\Qb\) would give \(\sum_j\gamma_j\alpha_j\pi^j=0\).
Transcendence of \(\pi\) over \(\Qb\) forces every coefficient of this
polynomial to vanish. Each participating \(\alpha_j\) is nonzero,
which proves linear independence. Each such value is itself transcendental
by \eqref{eq:bernoulli}.

To count these values uniformly we must control the zero coefficients.
For every nonzero \(f\), of any parity, termwise integration gives
\[
 \Gamma(x)L_f(x)=\int_0^\infty t^{x-1}H(t)\dd t,\qquad
 H(t)=\frac{\sum_{r=1}^D f(r)e^{-rt}}{1-e^{-Dt}}
 \qquad (x>1).
\]
The numerator is \(e^{-t}\) times a nonzero polynomial of degree at most
\(D-1\) in \(e^{-t}\). Thus \(H\) changes sign at most \(D-1\) times.
Its Mellin transform has at most as many distinct real zeros on \(x>1\)
as \(H\) has sign changes. Indeed, a function of constant sign that is
nonzero on an interval has a Mellin transform of strict sign. If \(t_0\)
is a sign-change point, \(H(t)\log(t/t_0)\) has exactly one fewer sign
change. Its Mellin transform, multiplied by \(t_0^{-x}\), is the derivative
of \(t_0^{-x}\int_0^\infty t^{x-1}H(t)\dd t\). Each differentiation is
justified locally for \(x>1\) by \(H(t)=O(1/t)\) at zero and
\(H(t)=O(e^{-t})\) at infinity, even after finitely many logarithmic
factors. Induction and Rolle's theorem give the claimed bound.

Since \(\Gamma(x)>0\), there are at most \(D-1\) real zeros of \(L_f\) on
\((1,\infty)\). A zero at a matching integer can occur. Take \(f(n)=-8\)
on multiples of three and \(f(n)=1\) otherwise. This even period-three
function satisfies \(L_f(x)=(1-9\cdot3^{-x})\zeta(x)\), so \(L_f(2)=0\). In general, at
least the number of eligible exponents minus \(D-1\) give distinct
transcendental values on the matching parity. This linear count completes
Theorem~\ref{thm:main}, with a cutoff depending only on \(D,\epsilon\).

\paragraph{Counting distinct values for an arbitrary profile.}
The same sign-change argument bounds repeated values. Every real value
\(c\) of \(L_f(x)\) has at most \(D\) preimages on \(x>1\). Indeed
\(\Gamma(x)(L_f(x)-c)\) has kernel \(H(t)-ce^{-t}\). With \(z=e^{-t}\),
the numerator divided by \(z\) is
\(\sum_{r=1}^D f(r)z^{r-1}-c(1-z^D)\), a nonzero polynomial of degree at
most \(D\). Hence there are at least \(N_{f,\delta}(s)/D\) distinct
irrational numbers uniformly for varying \(f\).

For each fixed \(f\) the full leading constants also count distinct
irrational numbers. If \(v\ge2\)
is the first nonzero coefficient index beyond 1, dominated convergence
gives
\[
 v^j\bigl(L_f(j)-L_f(j+2)\bigr)\longrightarrow f(v)(1-v^{-2})\ne0.
\]
Such a \(v\) exists by periodicity. Each parity subsequence is eventually
strictly monotone, so discarding finitely many initial terms suffices.

\newpage
\section{Prescribed support and simultaneous projections}\label{sec:projections}

Restricting the support of \(f\) can reduce the number of fractions
while leaving all the grid weights available. Consider an odd
period-eight profile, which vanishes at 0 and 4. Its allowed numerator
classes have \((j,8)\in\{1,2\}\). A reduced denominator \(b\) with
\((b,8)=4\) requires an even numerator on the original grid. Its
smallest possible grid denominator is \(2b\), so
\(\varphi(2b)=2\varphi(b)\le B\). For \(8\mid b\), the unit class
already permits the grid \(q=b\) and the full cutoff \(\varphi(b)\le B\).
The fraction count grows quadratically with the cutoff. Halving it for
the first class therefore quarters that class's contribution.

More generally, let \(\mathcal G\) be any nonempty set of divisors of
\(D\) containing \((j,D)\) whenever \(f(j)\ne0\). For each \(d\mid D\),
\(c_d\) below is the density coefficient for denominators with \((b,D)=d\),
and \(B/m_d\) is their totient cutoff. Put
\[
 c_d=\sum_{e\mid D/d}\mu(e)K_{de},\qquad
 m_d=\min_{\substack{g\in\mathcal G\\D/g\mid d}}
        g\prod_{\substack{p\mid g\\p\nmid d}}(1-1/p),\qquad
 G_{\mathcal G}=\sum_{d\mid D}\frac{c_d}{m_d^2}.
\]
Here \(\mu\) is the M\"obius function. An empty minimum is \(+\infty\)
and contributes zero.

\begin{corollary}\label{cor:support}
For these profiles the coefficient in Theorem~\ref{thm:main} can be taken
to be \(2K_D/\sqrt{G_{\mathcal G}}\).
\end{corollary}
\begin{proof}
The denominators required for whole classes \(\mathcal G\) are exactly
the \(b\ge2\) for which \(D/g\mid b\) and \(\varphi(gb)\le B\) for some
\(g\in\mathcal G\). In fact \(j/q=(j/g)/(q/g)\) with \(g=(j,D)\).
The integer \(j/g\) is coprime to \(D/g\). Thus the reduced
denominator \(b\) is divisible by \(D/g\), and \(gb\mid q\). Conversely
each reduced numerator \(a\) of such a \(b\) occurs as \(ga/(gb)\) with
\((ga,D)=g\). In particular the reduced fractions remain closed under
reflection.%
\footnote{In \texttt{checks/} (GitHub) or \texttt{anc/checks/} (Hexagon),
run \texttt{python3 grid\_checks.py}. It compares the denominator
description with direct enumeration on 3,110 combinations of support
and cutoff.}

For \(d=(b,D)\) the ratio \(\varphi(gb)/\varphi(b)\) is
\(g\prod_{p\mid g,\,p\nmid d}(1-1/p)\). The cutoff is therefore
\(\varphi(b)\le B/m_d\). By M\"obius inversion from
Lemma~\ref{lem:density}, the count of \(b\) with \((b,D)=d\) and
\(\varphi(b)\le x\) is \(c_dx+o(x)\). Partial summation gives
\(h=(G_{\mathcal G}/2+o(1))B^2\). This coefficient is positive since
all multiples \(b\) of \(D\) with \(\varphi(b)\le B/g\) occur for any
fixed \(g\in\mathcal G\). The proof of the bound for \(\log A\) and the
two determinant estimates now apply with \(G=G_{\mathcal G}\). Only
finitely many supports occur at fixed \(D\), so a common cutoff suffices.
\end{proof}

In the period-eight example \(c_4=K_4-K_8=\kappa/6\) and \(c_8=K_8=\kappa/6\).
The two cutoffs give \(G_{\{1,2\}}=c_4/4+c_8=5\kappa/24\) and hence
the coefficient \(2\sqrt{2\kappa/15}\). For unit support alone the
coefficient is \(2\sqrt{\kappa/6}\).

\paragraph{Simultaneous detection for all rational directions.}
Let \(\mathcal V\) be an \(r\)-dimensional rational vector space of
\(D\)-periodic functions, \(r\ge1\). Suppose the uniform bound for the
chosen parity at a fixed cutoff guarantees at least \(M\ge1\) irrational
indices for every nonzero \(f\in\mathcal V\), where \(M\) is an integer.
There are \(\lceil M/r\rceil\) disjoint sets of at most \(r\) exponents
each, such that \emph{on each set} every nonzero \(f\in\mathcal V\)
has an irrational value. The sets are common to all \(f\), although
the exponent witnessing irrationality within a set may depend on \(f\).
Indeed, after deleting fewer than \(M\) indices,
the remaining rational-linear maps \(f\mapsto L_f(j)+\Q\) into
\(\R/\Q\) have trivial common kernel. Choose maps successively that lower
the dimension of the intersection of kernels, until it reaches zero.
This uses at most \(r\) indices. Remove those indices and repeat. For
the quartic character modulo five this produces disjoint pairs or
singletons that work simultaneously for all rational directions \((a,b)\).

\paragraph{Verification.}
An independent AI audit of the 18 November 2026 working proof verified
the uniform constants for both parities, the signed nonvanishing
criterion, the arithmetic normalization and the matching-parity conclusion.
A separate exposition review examined the ten-page manuscript of the same date.


\begin{thebibliography}{99}
\bibitem{Dressler}
R.~E.~Dressler, \href{https://doi.org/10.2140/pjm.1970.34.371}{A density
which counts multiplicity}, \emph{Pacific J. Math.} \textbf{34} (1970), 371--378.
\bibitem{Fauzan}
A.~Fauzan, \href{https://doi.org/10.5281/zenodo.22826419}{\(\zeta(5)\) is
irrational}, Zenodo, 17 September 2026.
\bibitem{Fischler}
S.~Fischler, \href{https://doi.org/10.1112/jlms.12290}{Irrationality
of values of \(L\)-functions of Dirichlet characters},
\emph{J. London Math. Soc.} \textbf{101} (2020), 857--876.
\bibitem{FLSZ}
S.~Fischler, L.~Lai, J.~Sprang and W.~Zudilin,
\href{https://arxiv.org/abs/2611.16156}{Many more odd zeta values are
irrational}, arXiv:2611.16156 (2026).
\bibitem{FSZ}
S.~Fischler, J.~Sprang and W.~Zudilin,
\href{https://doi.org/10.1112/S0010437X1900722X}{Many odd zeta values are
irrational}, \emph{Compos. Math.} \textbf{155} (2019), 938--952.
\bibitem{KT}
V.~Kumar and R.~Tosi, \href{https://arxiv.org/abs/2610.41458}{Irrationality
of values of \(L\)-functions for real Dirichlet characters},
arXiv:2610.41458 (2026).
\bibitem{LY}
L.~Lai and P.~Yu, \href{https://arxiv.org/abs/1911.08458}{A note on
the number of irrational odd zeta values}, \emph{Compos. Math.}
\textbf{156} (2020), 1699--1717.
\bibitem{Mistiaen}
L.~Mistiaen, \href{https://arxiv.org/abs/2512.02612}{Ind\'ependance
lin\'eaire de valeurs de fonctions \(L\) de Dirichlet}, arXiv:2512.02612 (2025).
\bibitem{DLMF}
F.~W.~J.~Olver et al., eds., \href{https://dlmf.nist.gov/24.8}{NIST
Digital Library of Mathematical Functions}, \S24.8(i), Fourier series
for Bernoulli polynomials.
\bibitem{Sprang}
J.~Sprang, \href{https://arxiv.org/abs/1802.09410}{Infinitely many odd
zeta values are irrational. By elementary means}, arXiv:1802.09410 (2018).
\bibitem{Beta}
twinheterodox,
\href{https://hexagonmath.org/2611.00600v1}{An
asymptotic lower bound for the number of irrational even beta values},
Hexagon 2611.00600v1 (2026).
\bibitem{Zdet}
W.~Zudilin, \href{https://doi.org/10.1007/s00365-016-9333-7}{A determinantal
approach to irrationality}, \emph{Constr. Approx.} \textbf{45} (2017), 301--310.
\end{thebibliography}
\end{document}